\pdftrailerid{}\pdfsuppressptexinfo=15
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\newcommand{\plate}[3]{\begin{figure}[!htbp]\centering
  \includegraphics[width=\linewidth]{figures/#1.pdf}
  \caption{#2}\label{#3}\end{figure}}
\newcommand{\papertitle}{Stationary snapshots on a driven ring and a switchable ladder}
\hypersetup{pdftitle={Stationary snapshots on a driven ring and a switchable ladder},pdfauthor={Mark Gladden - Astra 6.2 Ultra},pdfsubject={Stationary inference for controlled continuous-time Markov chains},pdfkeywords={stationary snapshots; inverse problems; kinetic barriers; sensor placement; entropy production; continuous-time Markov chains}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ep}{\mathcal S}
\newcommand{\asym}{\asymp}
\DeclareMathOperator{\KL}{KL}

\title{\papertitle}
\author{Mark Gladden - Astra 6.2 Ultra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can stationary observations at a few fixed sites reveal a driven system's entropy per jump? Consider a labeled ring of \(n\) sites with bounded nearest-neighbor rates and known unit local drift. With \(k=o(n/\log n)\) predetermined reporters, no polynomial number of independent stationary snapshots suffices for uniformly accurate estimation at a fixed small tolerance, even with adaptive positive barrier controls. Evenly spaced reporters at order \(n/\log n\) suffice using only factor-two gates. On a ladder of two such rings with separately gated bidirectional rungs, a single fixed binary reporter recovers all local rates in the unit-drift time convention. The panel uses \(O(n)\) settings and \(O(n^2\eta^{-2}\log(n/\delta))\) snapshots for uniform parameter error \(\eta\) with failure probability at most \(\delta\). Its positive rung floor decreases with size and tolerance. For full-profile recovery restricted to this panel, the bound is sharp up to the logarithm at fixed confidence. Comparing two lower-rail clocks eliminates the unknown speed of a reference rung. The contrast remains informative on at least one of two lower-rail settings even when three of the four individual response curves are exactly flat.
\end{abstract}

\section{Two experiments}

Place a light on site zero of a ring. At each reading the light says only whether the particle is there. Between readings one may change the kinetic barrier on \emph{any} edge and let the system reach its stationary state. Can a distant region with a different entropy cost per jump be detected? On a 256-site ring we exhibit two rate arrays for which the entropy costs differ by \(0.2152\), yet no barrier configuration separates the probabilities of a flash by more than \(1.36\times10^{-20}\). On a ladder with 256 columns a related pair can be distinguished at a single setting with probability separation \(1.42\times10^{-4}\). More importantly, a fixed panel of ladder settings works for \emph{every} allowed rate array, without knowing where it differs. The target on each graph is its own uncontrolled entropy per jump. Adding a rail need not preserve the original ring's entropy.

\paragraph{Observation model.}
The vertices and edges are labeled (Figure~\ref{fig-geometries}). On each ring of size \(n\ge3\), vertex \(i\in\mathbb Z/n\mathbb Z\) has baseline rates \(1+b_i\) to \(i+1\) and \(b_i\) to \(i-1\), where \(1/3\le b_i\le1\). Unit drift is a rate constraint at each site and sets the time unit. On the ladder there are separate profiles \(b^U,b^L\) on the upper and lower rails. At column \(i\) the downward rate is \(k_i h_i\) and the upward rate is \(h_i\), with \(k_i,h_i\in[c_*,C_*]\subset(0,\infty)\). The bounds are known, the arrays are not. A setting multiplies both baseline rates on each undirected edge by its own known positive multiplier. The original system has all multipliers one. Each sample is an independent draw from the stationary law at its chosen setting. The ring readout names the occupied reporter in a fixed set \(R\), or returns a null symbol. The ladder readout is one bit for a preassigned upper vertex \(r\). No transitions, elapsed times or occupancies on the other rail are measured.

\plate{01-geometry}{Observation and control geometries (schematic). A dot inside a circle marks the fixed reporter. On the ring, the two directions of each edge share its multiplier. The ladder sketch shows the two-rung speed experiment, with the upper rail left at baseline and the probe and anchor independently controlled. Dashed rungs are shut only in the ideal calculation; the implemented panel uses a positive floor.}{fig-geometries}

\pagebreak[4]
Write \(Q\) for the original row generator and \(\pi Q=0\), \(\pi\one=1\). In natural units the mean entropy per jump is
\begin{equation}\label{entropy}
 \ep=\frac{\displaystyle\sum_{a\ne b:Q_{ab}>0}\pi_a Q_{ab}
                         \log(Q_{ab}/Q_{ba})}
                 {\displaystyle\sum_{a\ne b}\pi_a Q_{ab}}.
\end{equation}
Stationarity cancels the additional term in \(\log(\pi_a Q_{ab}/\pi_b Q_{ba})\). All bounds below concern independent samples, not the cost of switching gates, installing actuators, or waiting for stationarity.

\begin{theorem}[Fixed reporters on a ring]\label{ring}
For every predetermined layout of \(1\le k\le n\) reporters with \(L=\lfloor n/(2k)\rfloor-1\ge1\), uniform estimation of \(\ep\) to error less than \((\log 2)/12\) with success probability \(2/3\) requires at least \(c2^L/k\) samples, even with adaptive unbounded positive multipliers. Conversely, suppose \(k\ge2\) and the largest clockwise gap between consecutive reporters is \(D\). For \(0<\eta\le\eta_0\) and \(0<\delta<1/2\), every \(b_i\) and \(\ep\) can be estimated to error \(O(\eta)\) with probability \(1-\delta\). Sufficient sample counts are
\[
 O\bigl(n4^D\eta^{-2}\log(n/\delta)\bigr)
 \quad\text{or}\quad O\bigl(n^3 16^D\eta^{-2}\log(n/\delta)\bigr),
\]
the latter using only unit and half gates. Thus \(k=o(n/\log n)\) is insufficient for polynomial cost, and evenly spaced \(k=\Omega(n/\log n)\) suffice at fixed accuracy and confidence.
\end{theorem}

\begin{theorem}[One reporter on a ladder]\label{ladder}
There are constants \(c_0,C,\eta_0>0\) depending only on the class bounds such that for \(n\ge8\), \(0<\eta\le\eta_0\) and \(0<\delta<1/2\), a deterministic panel of at most \(22n\) settings and a decoder recover all \(4n\) parameters \(b_i^U,b_i^L,k_i,h_i\) within \(\eta\) in maximum norm with probability at least \(1-\delta\). The required number of bits is at most \(C n^2\eta^{-2}\log(n/\delta)\) up to integer rounding. The horizontal multipliers lie in \([1/2,2]\), and all rung multipliers lie in \([c_0\eta n^{-3},1]\). Consequently the rates of the original generator and its entropy per jump are estimable with polynomial sample complexity.
\end{theorem}

For the ring the stationary probabilities are convex combinations with weights the experimenter controls. Coefficients of distant edges decay geometrically. In the ladder one fully open bridge, with the remaining rungs nearly shut, can put a remote local occupancy into the normalization of the \emph{entire} upper rail. Varying the lower gates at three settings determines that normalization. The speed of the bridge itself is invisible in this experiment. We recover it by introducing a second rung and contrasting two clocks on just one rail. Sections~\ref{sec-cal}--\ref{sec-stat} prove that the contrast remains statistically effective even where individual responses vanish.

\paragraph{Related work.}
Derrida solved the forward periodic hopping recurrence \cite{Derrida}. Coupled periodic pathways are classical transport models \cite{SK}. Forward gluing of finite jump processes is studied by M\'elyk\'uti and Pfaffelhuber \cite{MP}. Static barrier responses satisfy thermodynamic bounds \cite{OGH}. Bao and Liang relate them to mean first-passage times at infinitesimal and finite perturbations \cite[Eqs.~(3a), (16a)]{Bao}. Bebon and Speck establish mutual linearity for steady-state responses \cite{BS}. Dal Cengio et al.\ obtain affine current relations when removing the controlled input edges leaves the graph connected \cite[Sec.~3]{DC}. Our observable is an occupancy and no current is imposed or read. We use these familiar structures in deriving a uniformly conditioned inverse under symmetric interventions. Transition-based waiting-time observations can yield unicyclic thermodynamic information from a single observed edge \cite{ME}; the observations here contain no such time record. Neither the ring threshold nor the ladder decoder is a statement about passive trajectory inference.

\section{Current coordinates on a rail}\label{sec-rail}
Index a clockwise edge by its tail \(e\), and let \(x_e\) be its gate multiplier. Write \(q_e=b_e/(1+b_e)\), \(T=\prod_e q_e\). Define the \(n\times n\) matrix \(d\) by
\begin{equation}\label{columns}
 d_{\ell\ell}=\frac{1}{(1+b_\ell)(1-T)},\qquad
 d_{\ell e}=d_{\ell,e-1}q_e\quad(e\ne\ell),
\end{equation}
progressing clockwise from \(\ell\). The entry \(d_{\ell e}\) is the mass of site \(\ell\) on cutting edge \(e\).

\begin{lemma}\label{kernel}
For a signed row vector \(a\) on the rail with clockwise edge currents \(J_e=x_e((1+b_e)a_e-b_{e+1}a_{e+1})\),
\[
 a_\ell=\sum_e d_{\ell e}\frac{J_e}{x_e},\qquad
 \sum_\ell a_\ell=\sum_e\frac{J_e}{x_e}.
\]
In particular each column of \(d\) sums to one and the isolated rail law is
\begin{equation}\label{mix}
 p_\ell(x)=\frac{\sum_e d_{\ell e}/x_e}{\sum_e1/x_e}.
\end{equation}
For clockwise distance \(m\) from \(\ell\) to \(e\),
\(\frac12 4^{-m}\le d_{\ell e}\le 2^{-m}\). Uniformly in \(n\),
\(\sup_\ell\sum_e|d_{\ell e}(b)-d_{\ell e}(b')|
 \le C\|b-b'\|_\infty\).
\end{lemma}
\begin{proof}
Set \(s_e=(1+b_e)a_e\). Then \(s_e=J_e/x_e+q_{e+1}s_{e+1}\), and iteration over a circuit gives \eqref{columns} after division by \(1-T\) and \(1+b_\ell\). Summing the current equations gives the second formula. Unit input at edge \(e\) has zero flux along the path left by its deletion, and has positive entries and total mass one. For stationarity on the intact ring all \(J_e\) are equal, giving \eqref{mix}. Since \(q_e\in[1/4,1/2]\), \(T\le2^{-n}\) and the diagonal factor lies in \([1/2,1]\). In a direction of sup norm one each logarithmic derivative of \(q_e\) is bounded by a constant. The derivative of \(T\) costs at most \(Cn2^{-n}\). The coefficient at distance \(m\) therefore changes at speed at most \(C2^{-m}(1+m+n2^{-n})\). Sum over \(m\) and integrate on the line segment between the arrays.
\end{proof}

At \(x=\one\) we have \(1/2\le np_\ell(\one)\le2\). For all \(x_e\in[1/2,2]\), \(np_\ell(x)\) stays in a fixed positive compact interval and is uniformly Lipschitz in \(b\). If \(x^{e}\) denotes the half gate on \(e\) with all others one, then
\begin{equation}\label{half}
 (n+1)p_\ell(x^{e})=np_\ell(\one)+d_{\ell e}.
\end{equation}
The baseline law generally is not uniform.

\section{The information threshold on a ring}\label{sec-ring}
\begin{proof}[Proof of Theorem~\ref{ring}]
Let \(A\) have \(b_i=1\) everywhere. Let \(U\) be the union of the clockwise arcs of sites at distances \(0,\ldots,L\) from each reporter. Its size is at most \(k(L+1)\le n/2\), even if the arcs overlap. In \(B\), set \(b_i=1\) on \(U\) and \(b_i=1/3\) off \(U\). For a reporter \(r\) and any edge within clockwise distance \(L\), the two coefficients \(d_{re}\) agree except for the factor \(1/(1-T)\), whose difference is at most \(C2^{-n}\). Both tails are bounded entrywise by \(2^{-L}\). The mixture weights in \eqref{mix} do not depend on the model. For \emph{every} gate setting, the difference of each reported probability is at most \(C2^{-L}\). Including the null outcome gives total variation at most \(Ck2^{-L}\).

Couple two adaptive experiments with the same internal randomness. Whenever the history agrees, the next action is the same and a maximal coupling of the next categorical observations disagrees with probability at most \(Ck2^{-L}\). After \(N\) draws, transcript variation is at most \(CNk2^{-L}\). A test with both errors at most \(1/3\) needs variation at least \(1/3\).

At baseline \(J=1/n\), so the numerator of \eqref{entropy} is \(n^{-1}\sum_i\log(1/q_i)\) by summing the log rate ratios around the circuit. Activity is \(\sum_i p_i(\one)(1+2b_i)\le3\). Thus \(\ep_A=(\log 2)/3\) whereas \(\ep_B\ge(\log 2)/2\). An estimator as stated provides a test by its distance to these two targets. All baseline site probabilities lie between \(1/(2n)\) and \(2/n\) in both models. Moreover the real Dirichlet form at baseline dominates \(c/n\) times the cycle sum of squared differences. Cauchy--Schwarz along paths of length at most \(n\) bounds the variance by \(Cn^2\) times the form, yielding polynomial baseline \(L^2\) relaxation.

For the upper bound assign each \(i\) its nearest \emph{strictly preceding} reporter \(r\), so \(1\le\operatorname{dist}(r,i)\le D\). By \eqref{columns}, \(q_i=d_{ri}/d_{r,i-1}\), and both entries are at least \(4^{-D}/2\). To measure a column, set its gate to \(u\le c\eta4^{-D}/n\) and leave other gates one. By \eqref{mix} the total weight on other columns is at most \(nu\), so the bias is a small \(O(\eta)\) fraction of either entry. A multiplicative Chernoff bound for \(C4^D\eta^{-2}\log(n/\delta)\) snapshots at each setting controls the relative errors for all at most \(2n\) requested entries. Alternatively \eqref{half} obtains every entry from the baseline and \(n\) half gates. Hoeffding's inequality with \(Cn^2 16^D\eta^{-2}\log(n/\delta)\) draws at each setting makes the needed probabilities accurate to \(c\eta4^{-D}/n\). Subtraction then achieves the same relative accuracy. Clip the resulting ratios to \([1/4,1/2]\) before inverting \(b=q/(1-q)\). On the joint good event all errors are \(O(\eta)\). Outside it one can use arbitrary admissible defaults. By Lemma~\ref{kernel}, the unperturbed law shifts in \(\ell^1\) by \(O(\eta)\), and the two sums defining \(\ep\) shift by \(O(\eta)\) since the rates stay bounded and positive. Activity is bounded below. This proves the claims.
\end{proof}

The optimal-layout threshold distinguishes polynomial from superpolynomial cost, not the optimal exponent. A layout sampled afresh against a fixed nonadversarial system is not the minimax order of choices used in the lower bound.

\section{Calibration through one bridge}\label{sec-cal}
Consider first an idealized setting in which only rung \(s\) is open. Its removal would disconnect the two rings, but this one-rung setting is connected. Write \(u=u(x)\), \(v=v(y)\) for the isolated upper and lower laws computed at the indicated horizontal gates. Since the bridge carries zero stationary current, the full law is \((\alpha u,(1-\alpha)v)\) with \(\alpha=v_s/(v_s+k_su_s)\). The reciprocal of the upper reporter probability is
\begin{equation}\label{resp}
 Z_y=\frac1{P(x,y)}=A+\frac{B}{v_s(y)},\qquad
 A=1/u_r(x),\qquad B=k_s u_s(x)/u_r(x).
\end{equation}
Although the speed \(h_s\) has disappeared, both unknown rails can be calibrated from this one probability.

Let \(i=s+1\). Use the labels \(0,a,b,m\) on either rail for baseline, a half gate on \(s\), a half gate on \(i\), and simultaneous \(2/3\) gates on \(s,i\), respectively. The last three settings have equal sums of inverse multipliers, and \(m\) is the midpoint in \emph{inverse multipliers}. Equation~\eqref{half} gives
\begin{equation}\label{vgap}
 v_s(m)=\tfrac12(v_s(a)+v_s(b)),\qquad
 v_s(a)-v_s(b)=\frac{d^L_{ss}(1-q_i^L)}{n+1}
                  \ge\frac{1}{4(n+1)}.
\end{equation}
Averaging the observed probabilities or their reciprocals would not give this midpoint.

At a fixed upper setting \(x\) read \(Z_a,Z_b,Z_m\). Write
\begin{align}
 R&=\frac{Z_a-Z_m}{Z_m-Z_b}=\frac{v_s(b)}{v_s(a)},&
 A&=\frac{Z_a-RZ_b}{1-R},&
 H(x)&=\frac{Z_a}{A}-1=\frac{k_su_s(x)}{v_s(a)}. \label{invertA}
\end{align}
These identities follow by substituting \eqref{vgap} into \eqref{resp}. For \(x=0\) also read \(Z_0\) and put \(R_0=(Z_a-A)/(Z_0-A)=v_s(0)/v_s(a)\). On the upper rail use the three settings \(0,a,b\) and form \(H\) for each. The two neighboring rates follow from
\begin{align}
 q_i^L&=\frac{R-\frac n{n+1}R_0}{1-\frac n{n+1}R_0},&
 q_i^U&=\frac{H(b)-\frac n{n+1}H(0)}
                {H(a)-\frac n{n+1}H(0)}. \label{invertrail}
\end{align}
Indeed, subtract the baseline term in \eqref{half}. The remaining two entries in each rail have ratio \(d_{s,i}/d_{ss}=q_i\).

\paragraph{Precision of calibration.}
Measure \(nP\), equivalently \(Z/n=1/(nP)\), to small absolute tolerance after rescaling. All \(nv_s,nu_s,nu_r\) and \(B\) in these settings are bounded above and below. The lower gap in \eqref{vgap} makes both normalized reciprocal gaps in \eqref{invertA} bounded below in magnitude: each is \(B\) times half the gap of \(v_s\) divided by \(n\) times a product of two occupancies. Also \(1-R\) stays positive uniformly, as do \(A/n\), \((Z_0-A)/n\), and \(H\). The two denominators in \eqref{invertrail} equal, respectively,
\[
 \frac{d^L_{ss}}{(n+1)v_s(a)}
 \quad\text{and}\quad
 \frac{k_s d^U_{ss}}{(n+1)v_s(a)} .
\]
They have positive lower bounds independent of \(s,n\). Thus error at most \(\xi\) in every \(nP\) gives \(O(\xi)\) error in all \(q_i\). Scan \(s\) once around the cycle, clip the estimates to their class intervals and invert \(q_i\). Compute \(v_s(a),u_s(0)\) from these fitted arrays via \eqref{mix} and set
\begin{equation}\label{recoverk}
 k_s=H(0)\,v_s(a)/u_s(0).
\end{equation}
Lemma~\ref{kernel} bounds the errors in the \emph{rescaled} occupancies by \(C\xi\). The resulting \(k_s\) errors are \(O(\xi)\) and can be clipped. No product of successively estimated local ratios around the circle enters this inference. Each \(s\) has used only ten settings (Figure~\ref{fig-panel}a).

\plate{02-panel}{The nonadaptive panel. (a)~For a bridge at \(s\), labels \(a\) and \(b\) halve edges \(s\) and \(i=s+1\), respectively; \(m\) applies \(2/3\) to both, and \(0\) is baseline. (b)~Both lower backdrops use both clocks. Clock~2 doubles only the lower horizontal multipliers. The nominal zero probe level uses the positive floor. All cells read the same upper reporter.}{fig-panel}

\section{Recovering a rung speed by changing a rail clock}\label{sec-speed}
Fix a probe \(i\) and put \(j=i+\lfloor n/2\rfloor\) cyclically. On either isolated rail with generator \(Q_x\) define a signed row vector \(g\) by
\[
 gQ_x=\mathbf e_j-\mathbf e_i,\qquad g\one=0 .
\]
The row \(\mathbf e_a\) is the unit mass at \(a\). Let \(I_{ij}\) be the clockwise arc of edges from \(i\) to \(j-1\). A current with the required divergence differs from its indicator by a constant, determined by zero total mass in Lemma~\ref{kernel}. Hence
\begin{equation}\label{green}
 D_e=\one_{\{e\in I_{ij}\}}-
       \frac{\sum_{f\in I_{ij}}1/x_f}{\sum_f1/x_f},\qquad
 g_\ell=\sum_e d_{\ell e}D_e/x_e .
\end{equation}
In particular \(g\) is bounded and uniformly Lipschitz in the rail parameters for the horizontal gates under consideration. Multiplying all horizontal gates by \(\lambda\) fixes \(p\) and replaces \(g\) by \(g/\lambda\).

We will need the size of \(g_j\). With \(m_\ell=\E_\ell \tau_j\) the mean hitting time of \(j\), \(m_j=0\) and \(Q_xm=-\one\) off \(j\). Stationarity gives \((Q_xm)_j=1/p_j-1\). Multiplying by \(g\) yields
\begin{equation}\label{hitting}
 -g_j=p_j\,\E_i\tau_j .
\end{equation}
This relation is used to establish a margin, not to require observations of the hitting time.

\paragraph{Two-rung experiment.}
Hold the upper rail at baseline. Use either baseline or a half gate on edge \(i\) of the lower rail. Keep rung \(j\) at one and introduce rung \(i\) at multiplier \(z\ge0\), initially with other rungs shut. Let \(I\) be the stationary downward flux at \(i\), so the downward flux at \(j\) is \(-I\). Rail stationarity and \eqref{green} give the two population rows
\[
 p^U=\alpha u-Ig^U,\qquad p^L=(1-\alpha)v+Ig^L .
\]
Putting \(S=k_j u_j+v_j\), the equation at \(j\) becomes
\[
 \alpha=v_j/S+IC_j,\qquad
 C_j=(k_jg^U_j+g^L_j-1/h_j)/S .
\]
The equation at \(i\) and the reporter value at \(r\) now read
\begin{align}
 F&=(v_jk_i u_i-k_ju_jv_i)/S, \nonumber\\
 L_i&=C_j(k_i u_i+v_i)-k_i g^U_i-g^L_i,\qquad
 H_r=C_j u_r-g^U_r, \label{defs}\\
 I&=zh_i(F+I L_i),\qquad P(z)=v_j u_r/S+I H_r . \nonumber
\end{align}
Consequently \(I=zh_i F/(1-a z)\) and \(P(z)=P(0)+\gamma z/(1-a z)\) near zero with \(\gamma=h_i F H_r\), \(a=h_i L_i\). This susceptibility still involves the unknown anchor speed \(h_j\). Repeat the experiment with \emph{only the lower horizontal multipliers} doubled. Neither the probe nor the anchor nor any other rung changes. The lower isolated law \(v\) stays fixed, but \(g^L\) halves. In particular \(F,S\) are the same, and the two slopes at zero satisfy
\begin{equation}\label{contrast}
 \gamma_1-\gamma_2=h_i K,\qquad K=\frac{F u_r g^L_j}{2S},
\end{equation}
where \(g^L\) is taken before doubling. The right-hand coefficient uses the recovered horizontal parameters and \(k_i,k_j\) but neither speed \(h_j,h_i\). The reporter need not be close to the probe.

\begin{lemma}[Excitation from two lower settings]\label{excite}
For \(n\ge8\) at least one of the two lower settings has \(|nK|\ge\kappa>0\), for a constant depending only on the class bounds. The scaled coefficients \(nK\) are uniformly Lipschitz in the already fitted parameters.
\end{lemma}
\begin{proof}
Write \(v^0=v(\one)\), \(v^i=v(x^i)\). Equation~\eqref{half} gives
\[
 \frac{v^i_i}{v^i_j}-\frac{v^0_i}{v^0_j}
 =\frac{d^L_{ii}-(v^0_i/v^0_j)d^L_{ji}}{nv^0_j+d^L_{ji}} .
\]
The ratio at baseline is at most four. Since \(d^L_{ii}\ge1/2\), \(d^L_{ji}\le2^{-\lfloor n/2\rfloor}\le1/16\) and \(nv^0_j\le2\), the difference is at least \(1/12\). For one of the two choices, \(v_i/v_j\) is at distance at least \(1/24\) from \(k_i u_i/(k_j u_j)\). Its difference from that target, multiplied by \(k_j u_jv_j/S\) and with the appropriate sign, is exactly \(F\). Now \(u_j,v_j\asym 1/n\) and \(nS\) is bounded above and below. On both lower settings \(v_j\ge1/(4n)\). At clock one any path from \(i\) to \(j\) uses at least \(\lfloor n/2\rfloor\ge n/3\) jumps and the total exit rate is at most three. The first \( \lfloor n/2\rfloor\) holding times have conditional expectations at least \(1/3\) given their states. By \eqref{hitting}, \(-g^L_j\ge1/36\). Since \(u_r/S\) has a positive lower bound, \eqref{contrast} proves the margin. For stability express \(nF\) and \(u_r/S\) using \(nu,nv,nS\) and then use Lemma~\ref{kernel} and \eqref{green}. No denominator tends to zero in these rescaled variables.
\end{proof}

If both predictions of \(nK\) have error at most \(\rho\le\kappa/4\), select a maximizer of the fitted absolute values. Its true magnitude is at least \(\kappa-2\rho\), and its fitted magnitude is at least \(\kappa-\rho\). This selection may take place \emph{after} both sets of readings are taken. Uniformity does not require both clock responses at the selected setting to be nonzero.

\paragraph{A finite slope estimator with a flat-curve guard.}
In \eqref{defs}, \(|C_j|\le Cn\), \(|nF|,|H_r|,|a|\le C\). At zero the two rail masses are \(v_j/S\) and \(k_ju_j/S\), both bounded away from zero. Every vertex thus has probability between \(c/n\) and \(C/n\). Choose \(2t\le1\) with \(t|a|\le1/8\) for all arrays, backdrops and clocks. Then \(|1-az|\ge3/4\) on \([0,2t]\), so \(|I|\le Ct/n\). At site \(\ell\) the upper and lower population changes from zero are respectively
\[
 I(C_j u_\ell-g^U_\ell),\qquad I(g^L_\ell-C_j v_\ell).
\]
The two parenthesized factors are bounded. Reducing \(t>0\) once more, by class constants alone, leaves each population at least \(c/(2n)\). This bound for \emph{all} vertices, not just the reporter, will justify reopening the suppressed rungs. Measure \(y=nP\) at \(z=0,t,2t\). Put
\[
 d_1=\frac{y(t)-y(0)}{t},\qquad d_2=\frac{y(2t)-y(0)}{2t},
 \qquad D=2d_2-d_1=\frac{y(2t)-y(t)}t.
\]
Here \(d_1,d_2\) denote scalar secants, not kernel entries. Direct substitution gives
\begin{equation}\label{secants}
 d_1=(1-2at)D,\qquad d_2=(1-at)D,\qquad
 n\gamma=(1-at)(1-2at)D .
\end{equation}
If all measured endpoints have error at most \(e\), define the estimated \(n\gamma\) to be zero when \(|\widehat D|\le4e/t\), and \(\widehat d_1\widehat d_2/\widehat D\) otherwise. This is absolute calibration of the guard, including the systematic bias discussed below. It does not use the unobserved signal as its noise scale.

Indeed, with \(\nu=e/t\), errors in \(d_1,d_2,D\) are at most \(2\nu,\nu,2\nu\). In the zero branch \(|D|\le6\nu\), giving error at most \(6(5/4)(9/8)\nu\). In the quotient branch \(|D/\widehat D|\le3/2\). When \(D=0\) the quotient branch cannot occur. Otherwise expand the numerator difference and the error from replacing \(D\) by \(\widehat D\). Using \(|d_1|\le(5/4)|D|\), \(|d_2|\le(9/8)|D|\) gives the following upper bound, in units of \(\nu\):
\[
 \tfrac32(2\cdot\tfrac98+\tfrac54)+\tfrac12
       +2\cdot\tfrac54\cdot\tfrac98\cdot\tfrac32 <12 .
\]
The contrast estimate has error at most \(24e/t\), even if one of its slopes is exactly zero. Upon division by the selected estimate of \(nK\), the absolute speed error is at most
\[
 \frac{24e/t+C_*\rho}{\kappa-\rho}.
\]
Here the term \(C_*\rho\) bounds the effect of the fitted coefficient because the true speed is at most \(C_*\). Neither the guard nor the choice of backdrop uses an unknown slope. There are \(2\cdot2\cdot3=12\) settings per probe. Figure~\ref{fig-panel}b displays this block. This step removes the ambiguity left by every single-bridge measurement.

\section{Positive gates and finite sampling}\label{sec-stat}
\begin{proof}[Completion of the proof of Theorem~\ref{ladder}]
Let \(Q_0\) be any ideal generator used in calibration or speed recovery, including the nominal level \(z=0\), where the anchor is fully open. Its stationary law \(\pi\) has all coordinates in \([c/n,C/n]\) as shown above. In \(L^2(\pi)\) its real Dirichlet form is
\[
 \mathcal{E}(f,f)=-\langle f,Q_0 f\rangle_\pi
  =\tfrac12\sum_{a,b}\pi_a(Q_0)_{ab}(f_b-f_a)^2 .
\]
This identity requires stationarity, not reversibility. The rails and the open rung (the calibration bridge or the anchor) form a connected graph of diameter \(O(n)\). Their edge-square sum is bounded by \(Cn\mathcal{E}\) because the corresponding directional rates are bounded below. In the pairwise formula for variance bound each squared difference by \(Cn\) times that edge-square sum along a connecting path. This yields \(\Var_\pi f\le Cn^2\mathcal{E}(f,f)\). The adjoint has the same real quadratic form, so Cauchy--Schwarz gives \(\|f\|_{2,\pi}\le Cn^2\|Q_0^*f\|_{2,\pi}\) on mean-zero functions.

Reopen each nominally closed rung at a common multiplier \(w\), including the probe if its nominal level is zero. The added generator \(E\) consists of disjoint two-by-two blocks with entries \(O(w)\) and with uniformly bounded ratios of coordinate weights inside a block. Thus \(\|E\|_{2,\pi\to2,\pi}\le Cw\) and \(E\one=0\). If the new stationary law has density \(1+f\) relative to \(\pi\), then \(\pi f=0\) and \(Q_0^* f=-E^*(1+f)\). Both sides lie in the mean-zero space. For \(Cn^2w\le1/2\),
\[
 \|f\|_{2,\pi}\le 2Cn^2w,\qquad
 \|f\|_\infty\le C' n^{5/2} w .
\]
In particular \(n|P_w-P|\le C'' n^{5/2}w\). Fix \(w=c_0\eta n^{-3}\) small enough that it is below \(t\) and the normalized bias is a sufficiently small known fraction of \(\eta\) in every cell. The reopened curves need not obey the ideal identities.

The true success probabilities in all cells are \(\asym1/n\). Binomial concentration gives statistical error at most \(\xi/n\) simultaneously in at most \(22n\) cells using \(Cn\xi^{-2}\log(n/\delta)\) independent bits in each. For instance the two-sided Bernstein bound has exponent at least \(cN\xi^2/n\) at that accuracy for \(N\) draws in one cell. Apply a union bound before selection. Taking \(\xi\) and the bias small fixed multiples of \(\eta\) gives an endpoint error \(e\) in the normalized probabilities sufficient for calibration, the coefficient margin and the guarded estimator. Compact clipping and fixed defaults at inadmissible intermediate values define the decoder also off this event. This proves the parameter and sample bounds. Passing from \(k_i,h_i\) to the rate \(k_i h_i\) costs only a class-dependent factor.
\end{proof}

\begin{corollary}\label{entsamp}
For \(n\ge8\), \(0<\delta<1/2\), and small \(0<\epsilon\le\epsilon_0\), \(O(n^4\epsilon^{-2}\log(n/\delta))\) ladder snapshots suffice for estimating \(\ep\) with error \(\epsilon\) and confidence \(1-\delta\).
\end{corollary}
\begin{proof}
At baseline all directional rates are bounded above and below by class constants and the degree is three. An \(O(\eta)\) parameter error perturbs each positive rate by a relative factor \(1+O(\eta)\). In the stationary tree formula each weight has \(2n-1\) rate factors and is positive, so each sum of tree weights and each normalized stationary component changes by a factor between \(\exp(-Cn\eta)\) and \(\exp(Cn\eta)\). For \(n\eta\) small the \(\ell^1\) change of \(\pi\) is \(O(n\eta)\). The logarithms in \eqref{entropy} are bounded, with perturbations \(O(\eta)\), and the activity has a uniform positive lower bound. Hence \(\ep\) changes by \(O(n\eta)\). Use the theorem with \(\eta=c\epsilon/n\). This propagation bound does not imply an optimal rate for the scalar.
\end{proof}

\begin{proposition}[A converse for the specified settings]\label{converse}
Fix the positive panel constructed above at target tolerance \(\eta\), including its floor \(w=c_0\eta n^{-3}\). Even adaptive choice among these settings requires \(\Omega(n^2\eta^{-2})\) bits for uniform full-profile reconstruction at tolerance \(\eta\) and success probability \(2/3\), for sufficiently small \(\eta\) and large \(n\).
\end{proposition}
\begin{proof}
Fix all parameters except \(b^U_i=b_0\pm2\eta\), where \(b_0\) is in the interior of its interval. This gives \(2^n\) profiles separated by \(4\eta\). The rescaled ideal means vary by at most \(C\eta\) between any two profiles uniformly over the panel. For one bridge use \eqref{resp}, and for two use \eqref{defs} with \(C_j/n,nF,L_i,H_r\) uniformly Lipschitz by Lemma~\ref{kernel} and \eqref{green}. The chosen small \(t\) keeps the flux denominator at least \(3/4\). For the actual panel, the approximation errors at the two profiles add at most \(C\eta\) in rescaled units. This last comparison uses the floor tied to the target tolerance, not a general sensitivity bound for positive controls. All probabilities are in \([c/n,C/n]\). Hence the divergence between two possible Bernoulli outputs is at most \(C\eta^2/n\), by \(\KL(p\Vert q)\le (p-q)^2/[q(1-q)]\). Conditioning on the common decision rule and using the chain rule, transcript divergence for \(N\) adaptive samples is at most \(CN\eta^2/n\). Under the uniform prior on profiles the mutual information is bounded by the average pairwise divergence, by convexity in the second argument. An \(\eta\)-accurate fit identifies all signs. Fano's inequality then requires at least \((2/3)n\log 2-\log 2\) mutual information. This proves the lower bound for this query family only. It does not apply to unrestricted ladder controls or the entropy alone.
\end{proof}
\section{Two tests of the contrast}

\subsection{A remote half-ring patch}\label{sec-patch}
Suppose \(4\mid n\), the reporter is at zero and the alternatives are known. On the ring let \(A\) be homogeneous with \(b=1\). Let \(B\) have \(b=1/3\) on \([n/4,3n/4)\) and \(b=1\) elsewhere. Away from the two interfaces, \(np_i(\one)\) differs from one by a geometrically decaying error in the clockwise distance to the next interface (and \(O(2^{-n})\)). Indeed, sum the homogeneous geometric series starting with \(1/(1+b_i)=1-q_i\) and bound the changed tail by Lemma~\ref{kernel}. Each half thus has mass \(1/2+O(1/n)\). The mean activity tends to \(7/3\) in \(B\) and its mean entropy per unit time is \((3/2)\log 2\). Its entropy per jump tends to \((9/14)\log 2\), compared with \((\log 2)/3\) in \(A\). The exact supremum of the probability difference at the reporter is \(\max_e|d^A_{0e}-d^B_{0e}|\), since the normalized inverse multipliers range over the open simplex. The supremum may require a limiting gate.

Now take a ladder with upper \(b=1\), all \(k=h=1\), and place the same alternatives on the lower rail. At baseline let \(w_i=p^U_i+p^L_i\), and define \(b_i^{\rm eff}=(p_i^U b_i^U+p_i^L b_i^L)/w_i\). Summing the two rail currents gives a constant \(J\) satisfying
\[
 J=w_i+w_i b_i^{\rm eff}-w_{i+1}b_{i+1}^{\rm eff}.
\]
Summing around the circuit gives \(J=1/n\); hence \(w_i\asym1/n\) by the rail formula. The same effective-current identity holds for general ladder rungs. Moreover lower bounds on their rates and upper bounds on exit rates bound the two populations in a column within a constant factor by stationarity. This does not make the trajectory projected on the columns Markov.

Summing the displayed identity over an interval shows that its column mass is its length divided by \(n\), up to \(O(1/n)\). On the symmetric-rung example the difference of the lane masses over an interval is its net downward flux there, hence is bounded by the two boundary currents on the upper rail, both \(O(1/n)\). Thus the altered lower vertices have total mass \(1/4+O(1/n)\). The total departure rate is four on ordinary vertices and \(8/3\) on altered ones. Off the bounded set of interface vertices the local entropy rate is \(\log((1+b_i)/b_i)\), since the forward and backward rates differ by one and the symmetric rungs contribute zero. Activity and entropy per unit time in \(B\) are therefore \(11/3+O(1/n)\) and \((5/4)\log 2+O(1/n)\). The limiting entropies per jump are \((\log 2)/4\) and \((15/44)\log 2\), differing by \((\log 2)/11\).

To distinguish these two alternatives set \(s=n/2\), retain its rung at one, use a half gate on lower edge \(s\), and leave the upper rail unchanged. For the isolated lower rail \(nv_s(\one)\to1\) in both systems. The diagonal \(d_{ss}\) tends to \(1/2\) in \(A\), \(3/4\) in \(B\). By \eqref{half} the half-gated \(nv_s\) tends to \(3/2\) and \(7/4\). Inserting uniform \(u\) in \eqref{resp} yields \(nP_A\to3/5\), \(nP_B\to7/11\); the separation tends to \(2/55\) after multiplication by \(n\). Reopening the other rungs at \(n^{-3}/100\) gives \(o(1)\) bias on this scale. The Bernoulli means and their difference have order \(1/n\). Thus \(O(n)\) samples suffice for this binary test at constant error, and \(\Omega(n)\) are necessary at this particular setting by the two-point divergence bound. The general decoder does not use the patch location.

\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
 & \multicolumn{2}{c}{Isolated ring} & \multicolumn{2}{c}{Ladder}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
 \(n\)&\(\sup_x|P_B-P_A|\)&\(\ep_B\)&\(n(P_B-P_A)\)&\(\ep_B\)\\
\midrule
 16 &\(1.56255\times10^{-2}\)&0.456419&0.037895&0.240743\\
 64 &\(3.81470\times10^{-6}\)&0.448263&0.036495&0.237409\\
256 &\(1.35525\times10^{-20}\)&0.446259&0.036397&0.236577\\
\bottomrule
\end{tabular}
\end{center}
\noindent The ring supremum uses rational path equilibrium for each deleted edge. An independent dense solve of the normalized full generator gives the displayed baseline entropies and the ladder probabilities at the specified positive setting. Figure~\ref{fig-patch} separates the raw probability contrast from its rescaled ladder limit.

\plate{03-remote-patch}{The known remote half-patch alternatives. (a)~The isolated ring supremum over all positive gates (circles) and the ladder difference at one specified positive setting (triangles), both on the same probability scale. (b)~Multiplying the ladder difference by \(n\) exposes the limit \(2/55\). Circles are evaluated at \(n=16,64,256\); triangles also include \(32,128\). No fit or sampling is involved. The examples do not compare the minimax bounds for unrestricted controls on the two graphs.}{fig-patch}

\subsection{Three exactly flat curves}\label{sec-flat}
Requiring two individually informative slopes is an invalid diagnostic, even with strictly positive multipliers. Consider \(n=2m\), \(i=0\), \(j=r=m\), and \(b^U=b^L=k=1\). Choose \(h_i=3/2\) and all other speeds except \(h_j\) equal to one. Use the original two backdrops and two clocks. Both baseline-backdrop curves have \(F=0\) in the ideal experiments. For the half-gated lower backdrop let
\[
 q=2^{-m},\qquad d_0=\frac{1}{2(1-q^2)},\qquad
 s=q d_0,\qquad A_0=\frac q{1+q}.
\]
On the baseline upper rail \(u_j=1/n\) and \(g^U_j=A_0-1/2\). At clock one the half-gated lower rail has
\[
 v_j=\frac{1+s}{n+1},\qquad v_i=\frac{1+d_0}{n+1},
 \qquad g^L_j=A_0+s-\frac{m+1}{n+1}(1+s).
\]
For these identities note that the kernel entries at \(j\) are \(d_0 2^{-\operatorname{dist}(j,e)}\), with total one and with sum \(A_0\) on the arc \([i,j)\). Halving edge \(i\) duplicates its weight \(s\) in the weighted row and increases the fraction of inverse multipliers on the arc to \((m+1)/(n+1)\). This gives the formulas by \eqref{half} and \eqref{green}. Choose
\[
 h_j=\left(\frac{g^L_j}{2}-\frac{v_j}{u_j}g^U_j\right)^{-1}.
\]
It is positive and bounded for large \(m\) and tends to four. At clock two this choice sets \(H_r=0\), by \eqref{defs} with \(r=j\). On the half-gated backdrop \(nv_i\to3/2\), \(nv_j\to1\), \(nS\to2\) and \(g^L_j\to-1/2\). Thus \(nF\to-1/4\) and \(nK\to1/32\). The clock-one curve carries the contrast. Thus three ideal curves are constant, even though the contrast remains of the order used in the theorem. This family is an example within compact bounds allowing its chosen speeds, not a statement for every preassigned interval.

Here is a finite instance retaining exact degeneracy even with \emph{all} gates positive. At \(n=8\), first take ideal closures and \(h_j=39015/6362\). Then \(F=-120/4399\), \(K=66480/19351201\) on the half-gated backdrop. In the order (baseline, clocks 1 and 2; half gate, clocks 1 and 2) the four slopes are
\[
 (0,0,99720/19351201,0).
\]
The last curve has constant value \(263/4399\); the contrast divided by \(K\) returns \(3/2\). Reopen the nominal zeros at \(w=1/409600\). With the same anchor speed the maximum change in \(nP\) on the twelve settings \(z=0,1/32,1/16\) is less than \(1.42\times10^{-7}\), with the nominal zero realized at \(w\). To make three curves \emph{exactly} flat again at the positive floor, change only the true anchor speed to
\[
 \frac{88437179679283351768184227381029867170178}
      {14421077153178144698874734438715108322111}.
\]
Figure~\ref{fig-flat} displays the changes from the positive-floor starting value for this retuned anchor.

\plate{04-three-flat}{Positive-floor example at \(n=8\), with the same axes for all four curves. Horizontal segments mark exact constancy, not small slopes hidden by rounding. Only the half-gated lower backdrop at clock~1 responds: the unscaled changes from \(P(w)\) at \(1/32\) and \(1/16\) are \(0.000144895222\) and \(0.000263421983\), respectively, rounded. Diamonds mark evaluated levels only. The other three curves have zero change at both levels.}{fig-flat}
For an exact check, form the \(16\times16\) matrix \(M\) from \(Q^\top\) by replacing its last row with ones. Order upper vertices first, then lower vertices, each from 0 to 7. On each horizontal edge with its actual multiplier \(x_e\) (including the lower clock) insert rates \(2x_e,x_e\) clockwise and counterclockwise, on each rung \(h_\ell z_\ell\) in both directions, and take diagonal entries as the negative row sums before transposing. Use \(z_j=1\), \(z_i\in\{w,1/32,1/16\}\), \(z_\ell=w\) elsewhere. For each setting let \(B=\det M\), \(A=\det M^{(4)}\), where \(M^{(4)}\) replaces column 4 (zero indexed) with the last basis vector. Evaluate the changes as \((A_zB_w-A_wB_z)/(B_wB_z)\) by rational elimination. Varying one rung produces a rank-one update, still of rank at most one after replacing a row or column. Thus at fixed other gates each determinant is affine in the probed multiplier. If the ratio equals \(c\) at two distinct positive levels, the affine function \(A_z-c B_z\) vanishes identically. The normalized stationarity system is invertible throughout the positive interval by irreducibility, so the ratio is constant there. This certifies flat curves, not merely equality at the sampled levels. The decoder does not know the retuned anchor speed.

\section{Numerical checks and limits}
For a separate forward check, one may assemble each full generator directly and solve \(\pi Q=0,\ \pi\one=1\). Only the reporter probability is passed to the decoder. For the ring, the half-gate inversion on heterogeneous examples with \((n,k)=(17,4),(42,8),(66,13)\) gives maximum absolute rate errors below \(1.3\times10^{-12}\) in floating-point calculations with exact-probability inputs. On the ladder, nine combinations of \(n=12,29,64\) with random, homogeneous and extremal piecewise profiles give maximum local parameter errors below \(3.2\times10^{-11}\) with ideal gates. On a 30-column random instance, reopening at \(10^{-5},10^{-7},10^{-9}\) gives respective maximum speed errors \(2.81\times10^{-3},2.81\times10^{-5},2.81\times10^{-7}\). These are tests of the identities, not finite-sample performance guarantees.

In a binomial experiment on a 20-column random ladder with \(10^{12}\) draws per setting and rung floor \(10^{-9}\), an illustrative decoder with a clipped secant ratio still had maximum speed error \(0.0443\). The guard in Section~\ref{sec-speed} is an absolute-error rule. This noisy example used the illustrative clipped decoder, not the guarded estimator of the theorem. Neither this run nor the polynomial exponent establishes convenient laboratory constants. The proof uses an extensive array of calibrated edge controls, an absolute horizontal drift convention and independent equilibration at each reading. A size-independent factor-two range suffices for the positive \emph{ring} result; no such range on the ladder rungs has been established. Adding an uncontrolled rail, using only a passive time series, or imposing unknown drifts changes the inverse problem. Neither a universal multicyclic criterion nor an unrestricted entropy sample lower bound on the ladder follows.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}